\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tabularx,xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage{thm-restate}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\we}{\textnormal{\textsc{Word Equation}}}
\newcommand{\xp}{\mathsf{XP}}
\newcommand{\eps}{\varepsilon}
\newcommand{\X}{\mathcal X}
\newcommand{\per}{\operatorname{per}}
\newcommand{\PP}{\mathcal{P}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\boxproblem}[4]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}
  \textbf{Input:}& #2\\
  \textbf{Question:}& #3\\
  \textbf{Parameter:}& #4\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{Word equation is in XP}
\author{Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}
\and Yuya Uezato\thanks{CyberAgent, Inc., Tokyo, Japan, and National Institute of Informatics, Tokyo, Japan.\newline Email: \texttt{uezato\_yuya@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Soh Kumabe and Yuya Uezato},
pdftitle={Word equation is in XP}}
\begin{document}
\maketitle
\begin{abstract}
We solve word equations of length $n$ with constants and $k$ distinct
variables in deterministic time $O_k(n^{k^2+k+1})$, allowing unrestricted
variable occurrences and empty values.
If a solution exists, we output a shortest one.
We prove that in every shortest solution each variable value has length
$O_k(n^k)$ and the common word has length $O_k(n^{k+1})$.
Both degrees are optimal even over a binary alphabet.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.3 Astra generated and simplified the proof of Theorem~\ref{thm:algorithm} and wrote this manuscript.

\section{Introduction}

Let $\Sigma$ be a finite nonempty alphabet.
A \emph{word equation} is an equality $U=V$ between two words over
$\Sigma$ and a set of variables disjoint from $\Sigma$.
Write $\X$ for the set of variables occurring in $U$ or $V$.
A \emph{solution} is a morphism $\sigma:(\Sigma\cup\X)^*\to\Sigma^*$
such that $\sigma(a)=a$ for every $a\in\Sigma$ and $\sigma(U)=\sigma(V)$.
In particular, $\sigma(X)$ may be the empty word $\eps$ for any $X\in\X$.

\boxproblem{Word Equation}
{A word equation $U=V$ with constants from $\Sigma$.}
{Does $U=V$ have a solution?}
{The number $k:=|\X|$ of distinct variables.}

Write $|w|$ for the number of symbols in $w$ and set $n:=\max\{2,|U|+|V|\}$.
We allow the alphabet to vary and encode each symbol explicitly in
$O(\log n)$ bits. The notation $O_k$ allows a computable factor
depending only on $k$.

For a solution $\sigma$ let $w_X:=\sigma(X)$ and let
$w:=\sigma(U)=\sigma(V)$ be the \emph{common word}.
A \emph{shortest solution} minimizes $\sum_{X\in\X}|w_X|$,
counting each variable once.
Call $\sigma$ \emph{minimal} if no solution shortens at least one
variable value without lengthening another.

\begin{restatable}{theorem}{algorithmtheorem}\label{thm:algorithm}
\we{} can be solved deterministically in time $O_k(n^{k^2+k+1})$
on a RAM. Within the same time one can output a shortest solution
or a solution minimizing the length of the common word, if one exists.
\end{restatable}

Thus \we{} is in $\xp$ parameterized by $k$.

Guti\'errez mentioned the question of polynomial-time solvability for a
fixed total number of variable occurrences~\cite[Section~6]{gut98} and
for a fixed number of distinct variables~\cite[Section~1]{gut}.
For one variable, Je\.z~\cite{one} gave a linear-time algorithm on a RAM.
For two variables, Ilie and Plandowski~\cite[Theorem~40]{ip} report
an $O(n^6)$ running time. Their argument uses a linear length bound
for one variable~\cite[Theorem~39]{ip}, for which we give a
counterexample in Appendix~\ref{sec:lower}.
D\k{a}browski and Plandowski~\cite{dp} report an $O(n^5)$ running time.
Manea, Nowotka, and Schmid~\cite[Section~1]{mns} asked whether a
polynomial-time algorithm exists for at most $k$ variables for some
$k\ge3$. As Je\.z~\cite[Section~1]{survey} noted in 2020, even
membership in $\mathsf{NP}$ was open for three variables.
For unrestricted $k$, Je\.z~\cite{space} gave a nondeterministic
algorithm using space linear in the bit length of the input.

If $V\in\Sigma^*$, we can try all length vectors in $\{0,\ldots,|V|\}^k$
and read the values from $V$ in $n^{O(k)}$ time.
Fernau, Schmid, and Villanger~\cite[Theorem~1 and Proposition~1]{fsv}
stated that this case is $\mathsf{W[1]}$-hard when parameterized by $k$,
even over a five-letter alphabet.
In general, $|\sigma(V)|$ is unknown. We show that for fixed $k$
it suffices to try polynomially many lengths for each variable.

For fixed $k$, Guti\'errez~\cite{gut} used linear Diophantine equations
to bound $j$ by a polynomial in $n$ whenever a power $u^j$ with
$u\ne\eps$ occurs in the common word of a minimal solution.
To bound the length of the common word, we also control the periods
of the variable values.

Since every variable occurs, shortening one value without lengthening
any other strictly decreases both $|w|$ and $\sum_{X\in\X}|w_X|$.
Thus minimizing either quantity gives a minimal solution.

\begin{restatable}{theorem}{lengththeorem}\label{thm:main}
In every minimal solution of $U=V$, each variable value has length
$O_k(n^k)$ and the common word has length $O_k(n^{k+1})$.
\end{restatable}

In Appendix~\ref{sec:lower} we give binary word equations whose unique solution
has $|w_X|=\Theta_k(n^k)$ for every $X$ and $|w|=\Theta_k(n^{k+1})$.

Given \cref{thm:main}, we enumerate length vectors and equate letters
at corresponding positions to prove \cref{thm:algorithm}.

We also prove a local bound independent of $n$.
In a minimal solution with nonempty variable values, a factor of
period $p$ in the common word has length at most $k^{O(k)}p$ if $p$ is at least the length
of every block of consecutive constants and less than the least period
of every variable value.

\paragraph{Organization.}
In \cref{sec:enumeration} we derive the algorithm of \cref{thm:algorithm}
from the length bounds of \cref{thm:main}.
In \cref{sec:length} we prove \cref{thm:main} using two estimates on periods.
\Cref{sec:period} bounds the length of repetitions.
\Cref{sec:tokens} bounds the minimum of the least periods of the variable
values in terms of the longest block of constants.
Appendix~\ref{sec:lower} gives matching lower bounds.

\section{The algorithm and the length bounds}\label{sec:algorithm}

\subsection{Enumerating lengths}\label{sec:enumeration}

We first derive \cref{thm:algorithm} from \cref{thm:main}.
Plandowski and Rytter~\cite[Theorem~3]{pr} gave a polynomial-time
algorithm for prescribed lengths given in binary. We use their
observation on positions~\cite[Section~2]{pr} with explicit words.
For fixed $k$ we use a RAM with $O_k(\log n)$-bit words.

\algorithmtheorem*
\begin{proof}
If $k=0$, compare $U$ and $V$ directly. If there are no constants, return the all-empty solution. Otherwise use the positive
integer $F_k$ from the proof of \cref{thm:main} in \cref{sec:length},
so that $|w_X|\le F_k n^k$ for every minimal solution.
Enumerate all vectors $(\ell_X)_{X\in\X}$ with
$0\le\ell_X\le F_k n^k$ in integers. For each vector, expand
each occurrence of $X$ to the list $(X,0),\ldots,(X,\ell_X-1)$,
empty when $\ell_X=0$. Keep each constant as one letter.
Discard the vector if the two expanded lists have different lengths.

Make an undirected graph with one vertex per constant occurrence in $UV$
and one vertex per pair $(X,i)$ with $0\le i<\ell_X$. For every position,
join the two entries at that position on the two sides, allowing loops
and repeated edges. Discard the vector if a connected component contains
two distinct constant letters. Otherwise label each component by its
constant, using the first constant in $UV$ if none occurs.
Read the labels at $(X,i)$ in order to obtain the value of $X$.
Keep a solution minimizing the chosen objective among all surviving
vectors. Report failure if none survives.

Every solution with the prescribed lengths assigns equal letters to the
ends of each edge, so its vector survives. Conversely, every occurrence
of $X$ uses the same vertices, and the two entries at each position
receive equal labels. Thus every surviving vector gives a solution.
By \cref{thm:main} the enumeration includes an optimum whenever the
equation is satisfiable.

There are at most $(F_k n^k+1)^k=O_k(n^{k^2})$ vectors.
The two expanded lists have total length $O_k(n^{k+1})$. Constructing the graph,
finding its components by depth-first search and reading a solution
take $O_k(n^{k+1})$ time per vector. Computing $F_k$ costs only a
function of $k$. This gives the claimed time bound.
\end{proof}

\subsection{From periods to lengths}\label{sec:length}

We derive \cref{thm:main} from two estimates for a minimal solution
with nonempty values. Positions start at zero, with $v[i]$ the letter
at $i$ and $v[i:j]$ the factor on $[i,j)$.
A positive integer $p$ is a \emph{period} of $v$ if
$v[i]=v[i+p]$ whenever $0\le i<i+p<|v|$.
For $v\ne\eps$ let $\per(v)$ be its least period.

Throughout the proof, $n$ is the original input length and $k\ge1$
is an upper bound on the number of distinct variables. Let $c$ be the
current number of constant occurrences on both sides together.
Substituting variable values may increase $c$, but the total number of
variable occurrences remains at most $n$.
When at least one variable remains and all values are nonempty, let
$r:=\min_{X\in\X}\per(w_X)$. For a value of least period $r$, we
bound the number of repetitions and the length of one period separately.

\begin{lemma}[Number of repetitions]\label[lemma]{lem:period}
Fix a minimal solution with nonempty values and let
$\PP:=\{X\in\X:\per(w_X)=r\}$. Every $X\in\PP$ satisfies
$\frac{|w_X|}{r}\le C_k(1+c/r)n^{|\PP|-1}$, where $C_k:=32(16k)^{2k}$.
\end{lemma}

The second estimate bounds $r$ by the maximum length of a constant block.
Here a \emph{gap} is the possibly empty block of constants between consecutive
variable occurrences or at either end of a side. A side without variables
has a single gap.

\begin{lemma}[Minimum period]\label[lemma]{lem:minimum}
There is a computable positive integer $B_k$ with the following property.
In a minimal solution with nonempty values, if every gap has length at
most $b$ for an integer $b\ge1$, then $r\le B_k b$.
\end{lemma}

We prove \cref{lem:period} in \cref{sec:period} and
\cref{lem:minimum} in \cref{sec:tokens}. We first show how the
two estimates give both bounds in \cref{thm:main}.

\lengththeorem*
\begin{proof}
If $k=0$, then $2|w|=c$. If $c=0$, the all-empty solution forces
every value in a minimal solution to be empty. Suppose $k,c\ge1$.
Fix a minimal solution and substitute all empty values. The restriction to the
remaining variables is minimal after each substitution, since any
improvement would extend to the original word equation.

While variables remain, let $r$ and $\PP$ refer to the current solution.
Each gap has length at most $c$, so \cref{lem:minimum} gives $r\le B_k c$.
Multiplying the bound in \cref{lem:period} by $r$ gives, for each $X\in\PP$,
$|w_X|\le C_k(c+r)n^{|\PP|-1}\le A_k c n^{|\PP|-1}$, where $A_k:=C_k(1+B_k)$.
Substitute the values of all variables in $\PP$ at once.

This step adds at most $n\cdot A_k c n^{|\PP|-1}$
constants. Thus $c$ grows by a factor of at most $(1+A_k)n^{|\PP|}$.
Since initially $c\le n$, after removing $j$ variables we have
$c\le (1+A_k)^j n^{j+1}$. At the next step, for every $X\in\PP$ we have
\[
 |w_X|\le A_k c n^{|\PP|-1}\le (1+A_k)^{j+1}n^{j+|\PP|}\le F_k n^k,
\]
where $F_k:=(1+A_k)^k$ and $j+|\PP|\le k$.
At the end both sides spell $w$, so $2|w|=c\le F_k n^{k+1}$.
\end{proof}

\section{Deleting whole periods using residues}\label{sec:period}

Fix a minimal solution with nonempty values. To prove \cref{lem:period},
fix $X\in\PP$ and let $T:=|w_X|$. If $T$ is too large, we will
delete at least one period from $w_X$ while preserving the word equation.
Each occurrence of a variable must lose the same letters, but the two
sides may split a repetition differently. We use residues modulo $T$
to make the two sides lose the same number of periods.

The same proof for periods below $r$ gives the following bound,
used in \cref{sec:tokens} to separate occurrences of equal factors.

\begin{lemma}\label[lemma]{lem:local-period}
In a minimal solution with nonempty values, suppose each gap has
length at most $b$ and $1\le b\le p<r$.
Every factor of $w$ of period $p$ has length at most $C_k p$.
\end{lemma}

For \cref{lem:period}
let $p:=r$ and $h:=c+p$. For \cref{lem:local-period} take $b\le p<r$
and let $h:=p$. Let $\PP_p:=\{X\in\X:\per(w_X)=p\}$. Thus
$\PP_r=\PP$, and $\PP_p$ is empty for $p<r$.
On either side, a factor of period $p$ covers at most $h$ constant
positions. Indeed, for $p<r$ it contains no whole variable occurrence
and therefore meets at most one gap.

In a word $v$ call a position $i\in[0,|v|-p)$ \emph{good} if
$v[i]=v[i+p]$, and \emph{bad} otherwise. A \emph{run} is a maximal
nonempty interval of good positions. A run in $w_X$ is called
\emph{local}. In an occurrence of $X$ on $[a,e)$ the good positions
in $[a,e-p)$ are exactly the copies of the local runs.

We will delete blocks of $p$ letters from local runs. The number of
blocks deleted from a run in $w$ must agree on both sides. The next lemma is the rational case of the weighted form of
Dirichlet's simultaneous approximation theorem stated by Kleinbock
and Weiss~\cite[Theorem~1.3]{kw}, with one common denominator.
Coordinates with $B_i=1$ impose no restriction on the denominator.
We give a direct proof using only integer residues.

\begin{lemma}\label[lemma]{lem:residues}
Let $T$ be a positive integer and let $\ell_1,\ldots,\ell_m$ be integers.
For positive integers $B_1,\ldots,B_m$ put $N:=\prod_{i=1}^m B_i$.
There are integers $1\le j\le N$ and $z_1,\ldots,z_m$ such that
$B_i|j\ell_i-Tz_i|<T$ for every $i$.
\end{lemma}
\begin{proof}
Take the $N+1$ vectors $q(\ell_1,\ldots,\ell_m)\bmod T$ for $0\le q\le N$,
using residues in $\{0,\ldots,T-1\}$. In coordinate $i$, partition
the residues into $B_i$ consecutive groups of sizes differing by at
most one, allowing empty groups. Two vectors lie in the same box.
Let $j$ be the positive difference of their indices. In coordinate
$i$ the difference of their residues is $j\ell_i-Tz_i$ for some integer
$z_i$, and has absolute value at most $\ceil{T/B_i}-1<T/B_i$.
For $m=0$ take $j=1$.
\end{proof}

\begin{proof}[Proof of \cref{lem:period,lem:local-period}]
For $p=r$ take $T:=|w_X|$ for any fixed $X\in\PP$.
For $p<r$ take $T:=|J_0|$ for any run $J_0$ in $w$.
We will prove $T<16hN$ with a number of boxes $N$ independent of $T$.

\paragraph{Choosing the coordinates.}
For each $Y\in\PP_p$ use the length $|w_Y|$ with $8kn$ groups.
When $p=r$, omit the entry for $X$, since every multiple of $T$
has residue zero. For $Y\notin\PP_p$ use the length of each local
run touching an end of $[0,|w_Y|-p)$, with $16k$ groups per length.
We call these runs \emph{end runs}. A local run touching neither end
is already a whole run in $w$ at every occurrence, since both
neighboring comparisons are bad.

There are at most $2k$ coordinates. Only the whole variable values
contribute a factor of $n$ each. Thus the number of boxes satisfies
$N\le(16k)^{2k}n^{|\PP|-1}$ for $p=r$ and $N\le(16k)^{2k}$ for $p<r$.

\paragraph{Choosing the deletions.}
Suppose $T\ge16hN$ and take $j$ from \cref{lem:residues}.
For each integer $\ell\ge0$ write $j\ell=TR(\ell)+E(\ell)$ with integer quotient
and remainder chosen so that $-T\le 2E(\ell)<T$. In particular,
$R(T)=j>0$ and $E(T)=0$. By \cref{lem:residues}, the remainder satisfies
$8kn|E(|w_Y|)|<T$ for every $Y\in\PP_p$ and
$16k|E(|I|)|<T$ for every end run $I$.

In each variable value delete the first $pR(|I|)$ letters of each
local run $I$. This is possible since $16pj\le16hj\le T$.
Indeed $R(\ell)=0$ for $\ell<p$, and for $\ell\ge p$ we have
$16pR(\ell)\le\ell+8p\le16\ell$.
For $Y\in\PP_p$ all comparisons are good and
$R(|w_Y|-p)=R(|w_Y|)$, since subtracting $jp$ from $E(|w_Y|)$
leaves it strictly between $-T/2$ and $T/2$. This also covers
$|w_Y|=p$, when both counts vanish.

\paragraph{Agreement on the two sides.}
Fix a run $J$ in $w$ and one side of the word equation. Let $t$ be the
number of blocks deleted in $J$ on this side. We claim that
$t=R(|J|)$. The equality holds if $J$ is a copy of a local run
touching neither end. Otherwise compute $t$ by applying $R$ to the
following lengths and summing over occurrences.
\begin{itemize}\setlength{\itemsep}{1pt}
\item For an occurrence of $Y\in\PP_p$ on $[a,e)$ meeting $J$,
use $|w_Y|$ if $[a,e-p)\subseteq J$. All positions in $[a,e-p)$
are good, so $[a,e-p)$ lies wholly in $J$ or misses $J$.
An empty $[a,e-p)$ contributes $R(p)=0$.
\item For $Y\notin\PP_p$ use the length of the local run copied
into $J$ from each occurrence, if one exists. Two local runs in
one occurrence would be separated by a bad comparison.
\end{itemize}

Let $L$ be the sum of the lengths used. Each variable occurrence
wholly in $J$ belongs to $\PP_p$ and contributes its exact length.
At most two occurrences meet $J$ only in part. In each, the length
counted differs from the length in $J$ by at most $p$, since only
the last $p$ positions are outside the interval of comparisons.
Thus $\bigl|L-|J|\bigr|\le 2p+h\le3h$. Each whole value is counted
at most $n$ times and each end run at most twice. Hence each of the
at most $2k$ lengths contributes less than $T/(8k)$ in absolute
remainder, counting all its occurrences. Since $jL-Tt$ is the sum of
these remainders, we obtain
\[
 \bigl|Tt-j|J|\bigr|\le |Tt-jL|+j\bigl|L-|J|\bigr|
 < T/4+3hj\le 7T/16 .
\]
Thus $t=R(|J|)$. In particular, for the counts $t_1,t_2$ on the two
sides we have $|T(t_1-t_2)|<T$. This multiple of $T$ must be zero.

Within $J$ each surviving letter moves left by a multiple of $p$
relative to the start of $J$. Thus both sides retain the same prefix
of the factor on $J$. No letters outside the runs are deleted, so
the new values solve the word equation. Minimality forces all deletions
to vanish. This contradicts $R(T)=j>0$, whether $T$ is the length of
the chosen variable value or of the chosen run. Thus $T<16hN$.

For $p=r$, dividing $T<16(c+r)N$ by $r$ proves \cref{lem:period}.
For $p<r$ a factor of length $\ell>p$ and period $p$ gives $\ell-p$ consecutive good
positions in some run $J$. Thus $\ell\le |J|+p\le 16p(16k)^{2k}+p
\le C_kp$, proving \cref{lem:local-period}.
\end{proof}

\section{Bounding the minimum period}\label{sec:tokens}

Fix a minimal solution with nonempty values and an integer $b\ge1$
bounding every gap length. To prove \cref{lem:minimum}, we cut the
common word at a fixed scale $a$ and at larger scales $d$. Each gap
gives a word equation describing how to replace pieces at scale $d$
by pieces at scale $a$. Even if we minimize the length of the longest
replacement, this length grows in proportion to $d/a$. We reduce the total
length of the equations to a function of $k$ alone. Two widely
separated scales cannot give the same reduced system.

\subsection{Cutting the common word}\label{sec:core}

Fix a variable $Z$ and let $E$ be the padded word equation $ZUZ=ZVZ$.
Cancellation preserves the solution set. The common word of $E$ is
$W:=w_Z w w_Z$. We use only the gaps $g=(X,B,Y)$ between consecutive
variable occurrences in $E$, where $B$ is the intervening constant
word, possibly empty. We have $|B|\le b$ even for the original end gaps.

Let $H:=12C_k$ and $a:=Hb$. We may assume $r\ge 2a$, since otherwise
$r<2Hb$. A \emph{scale} is an integer $d$ with $a\le d\le r/2$.

\begin{lemma}\label[lemma]{lem:spacing}
At any scale $d$, two distinct occurrences in $W$ of the same
word of length at least $d/3$ start more than $d/H$ apart.
\end{lemma}
\begin{proof}
Suppose the distance $s$ between the starts is at most $d/H$.
The occurrences overlap, so the repeated word has period $s$
and hence period $p:=\ceil{b/s}s$. Then
$b\le p<b+s\le2d/H<r$. By \cref{lem:local-period} applied to the
padded word equation $E$, the repeated word has length at most
$C_kp<2C_kd/H<d/3$, a contradiction.
\end{proof}

For each $X\in\X$ let $P_X(d)$ and $S_X(d)$ be the prefix and suffix
of $w_X$ of length $d$, respectively. We call $P_X(d)$ and $S_X(d)$ \emph{markers}.
A \emph{mark} is any position in $W$ where a marker starts.
We include overlapping occurrences and count each position once. In particular $0$ and
$|W|-d$ are marked. By \cref{lem:spacing}, any interval $I$
contains at most
\begin{equation}\label{eq:marks}
                         2k(1+H|I|/d)
\end{equation}
marks, in particular at most $K:=2k(1+2H)$ for $|I|\le2d$.

Cut $W$ at the marks. We give each piece a name that includes the
next $d$ letters, as in Plandowski's factorization~\cite[Section~10.2]{pl}.
The extra letters let us recognize cuts at a smaller scale.
Je\.z~\cite[Sections~4.2 and~4.3]{jez} also encoded the constants
between successive variables.

For consecutive marks $s<t$ let the \emph{token}
$c_d(s,t):=\langle W[s:t+d]\rangle_d$ be a letter named by the
word $W[s:t+d]$. The \emph{width} of the token is $t-s$, determined
by the length of its defining word. The width of a string of tokens
is the sum of their widths.
Write $T_d[i,j)$ for the string of tokens starting in $[i,j)$,
in order. For any two marks $s<t$, the word $W[s:t+d]$ determines
$T_d[s,t)$, since it contains every length-$d$ factor starting in $[s,t]$.

An occurrence of $X$ on $[i,e)$ has marks at $i$ and $e-d$.
Let $C_d(X):=T_d[i,e-d)$, which depends only on $w_X$.
We group the last $d$ letters of $w_X$ with the following gap.
For $g=(X,B,Y)$ following this occurrence, let $D_d(g):=T_d[e-d,e+|B|)$.
Both $e-d$ and $e+|B|$ are marks,
so $S_X(d)BP_Y(d)$ determines $D_d(g)$.
On either side the words $C_d(X)$ and $D_d(g)$ alternate and together
spell $T_d[0,|W|-d)$. By \cref{eq:marks}, since $|w_X|>d$ and $|B|<d$,
\begin{equation}\label{eq:pieces}
                 |C_d(X)|\le K|w_X|/d,\qquad 1\le |D_d(g)|\le K.
\end{equation}

\subsection{Equations for the gaps}\label{sec:step}

Let $\Gamma_d$ consist of the tokens occurring in the gap words
$D_d(g)$. For $d>a$ we seek a morphism $\phi:\Gamma_d^*\to\Gamma_a^*$
and words $A_X\in\Gamma_a^*$ satisfying
\begin{equation}\label{eq:step}
             \phi(D_d(g))=A_XD_a(g)
             \qquad\text{for every gap }g=(X,B,Y).
\end{equation}
The unknowns are the images of individual tokens and the words $A_X$.
The \emph{size} of a solution is the maximum length of a value
assigned to an unknown. Let $L_d$ be the minimum size of a solution
of \cref{eq:step}.
Related maps between scales appear in the search graph of Diekert,
Guti\'errez, and Hagenah~\cite[Sections~4.8 and~4.13--4.14]{dgh}.

\begin{lemma}\label[lemma]{lem:step}
For every scale $d>a$, \cref{eq:step} has a solution and
$d/(3(K+1)a)\le L_d\le Kd/a$.
\end{lemma}
\begin{proof}
For the upper bound, let $\widehat T_a[i,j)$ be $T_a[i,j)$ with
tokens outside $\Gamma_a$ erased. Define
$\phi(c_d(s,t)):=\widehat T_a[s,t)$ for tokens in $\Gamma_d$.
The mark at $t$ gives a mark at scale $a$ at $t$ for a prefix marker
or at $t+d-a$ for a suffix marker. Hence every mark at scale $a$
in $[s,t)$ has its successor by $t+d-a$. The defining word
$W[s:t+d]$ therefore determines $\phi(c_d(s,t))$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(425,85)
\put(27,53){\framebox(161,17){$S_X(d)$}}
\put(188,53){\framebox(49,17){$B$}}
\put(237,53){\framebox(161,17){$P_Y(d)$}}
\put(4,72){\makebox(46,12){$e-d$}}
\put(177,72){\makebox(22,12){$e$}}
\put(210,72){\makebox(54,12){$e+h$}}
\put(364,72){\makebox(68,12){$e+h+d$}}
{\color{ink}
\put(27,33){\line(1,0){210}}
\put(27,29){\line(0,1){8}}
\put(237,29){\line(0,1){8}}
\put(27,35){\makebox(210,16){$D_d(g)$}}
\put(27,6){\line(1,0){210}}
\put(27,2){\line(0,1){8}}
\put(123,2){\line(0,1){8}}
\put(237,2){\line(0,1){8}}
\put(27,10){\makebox(96,16){$A_X$}}
\put(123,10){\makebox(114,16){$D_a(g)$}}}
\put(100,12){\makebox(46,12){\small $e-a$}}
\put(254,27){\makebox(144,12)[l]{token starts at scale $d$}}
\put(254,0){\makebox(144,12)[l]{token starts at scale $a$}}
\end{picture}
\caption{The intervals used to expand $D_d(g)$ for $g=(X,B,Y)$ and
$h=|B|$. At scale $a$ we keep only tokens in $\Gamma_a$. The point
$e-a$ is marked at scale $a$ even if $e-d$ is not.}
\label{fig:gap}
\end{figure}

For an occurrence of $X$ ending at $e$, let
$A_X:=\widehat T_a[e-d,e-a)$. Since $e-a$ is marked at scale
$a$, the word $S_X(d)$ determines $A_X$. For $g=(X,B,Y)$,
concatenating the images gives $\widehat T_a[e-d,e+|B|)$.
Splitting at $e-a$ as in \cref{fig:gap} proves \cref{eq:step}, since
all tokens in $D_a(g)$ belong to $\Gamma_a$. Both $[s,t)$ for
$c_d(s,t)\in\Gamma_d$ and $[e-d,e-a)$ have length at most $2d$,
so \cref{eq:marks} bounds the image lengths by
$2k(1+2Hd/a)\le Kd/a$.

For the lower bound take a solution $\phi,A_X$ of size $L_d$.
We have $L_d\ge1$ since $E$ has a gap $g$ and $D_a(g)$
is nonempty. Define $\psi:\Gamma_a^*\to\Sigma^*$ by
$\psi(c_a(s,t)):=W[s:t]$, deleting the last $a$ letters of the
defining word. Each image has length at most $a+b\le2a$, and
$\psi(D_a(g))=S_X(a)B$. Extend $\chi:=\psi\circ\phi$ to all tokens
at scale $d$ by erasing those outside $\Gamma_d$. By \cref{eq:step},
\begin{equation}\label{eq:link}
             \chi(D_d(g))=U_X B,\qquad
             U_X:=\psi(A_X)S_X(a).
\end{equation}
Consequently $X\mapsto\chi(C_d(X))U_X$ solves $E$. Indeed, by \cref{eq:link} both sides expand to
$\chi(T_d[0,|W|-d))U_Z$.

Each token image under $\chi$ has length at most $2aL_d$, and
$|U_X|\le 2aL_d+a\le3aL_d$. By \cref{eq:pieces} the new value of $X$
has length at most
\[
       3aL_d\left(K|w_X|/d+1\right)
       \le 3(K+1)aL_d|w_X|/d .
\]
Minimality precludes shortening every $w_X$, so $d\le 3(K+1)aL_d$.
\end{proof}

\subsection{Reducing the number of equations}\label{sec:transfer}

\Cref{eq:pieces} bounds the length of each $D_d(g)$ but gives no bound
on the number of different words $D_d(g)$. We show that all but at
most one token in each $D_d(g)$ come from a bounded set. For the
remaining token we can set aside the part of its image that always
lies in $D_a(g)$ on the right of \cref{eq:step}.

\begin{lemma}\label[lemma]{lem:reduce}
For every scale $d>a$ there is a system $\mathcal S_d$ of word
equations of total length at most $K^{16}$ whose minimum solution
size lies in $[L_d-K,L_d]$. We count both sides and the equality
sign of each equation.
\end{lemma}
\begin{proof}
Call a string of consecutive tokens in $W$ at scale $d$ \emph{short}
if its width is at most $2d/3$. There are at most $K^2$ distinct
short strings. Indeed, for $T_d[s,t)$ with marks $s<t$ and
$t-s\le 2d/3$, the markers at $s,t$ overlap in at least $d/3$
letters. For each pair of markers, the first $\ceil{d/3}$ letters
of the second occur in the first at offset $t-s$.
By \cref{lem:spacing} there are at most $1+H$ offsets. The two
markers and the offset determine $W[s:t+d]$ and hence $T_d[s,t)$.
Including $\eps$ gives at most $1+(2k)^2(1+H)\le K^2$ choices.

Call a token of width greater than $2d/3$ \emph{wide}.
Each $D_d(g)$ has width $d+|B|<4d/3$. Write $D_d(g)=P\alpha Q$,
where $P\alpha$ is the shortest prefix of width greater than $2d/3$
and $\alpha$ is its last token. Then $P,Q$ are short and any
wide token in $D_d(g)$ must be $\alpha$.

\paragraph{Removing suffixes.}
Fix a solution $f,F_X$ of \cref{eq:step} of size $L_d$. For each
gap $g=(X,B,Y)$ align the two sides of
\begin{equation}\label{eq:split}
                  f(P)\,f(\alpha)\,f(Q)=F_X\,D_a(g).
\end{equation}
If $\alpha$ is wide, the positions of $f(\alpha)$ covered by $F_X$
form a prefix of $f(\alpha)$, possibly empty. Over all gaps containing
$\alpha$, let $u_\alpha$ be the longest such prefix and write
$f(\alpha)=u_\alpha v_\alpha$. Then $v_\alpha$ lies entirely in
$D_a(g)$ at every occurrence, so $|v_\alpha|\le K$.
For a short token $\beta$ let $u_\beta:=f(\beta)$ and $v_\beta:=\eps$.

For each gap $g$ let $R_g$ be $D_a(g)$ with $v_\alpha$ deleted
at the position specified by \cref{eq:split}. In particular
$R_g=D_a(g)$ if $v_\alpha=\eps$. Let $\mathcal U:=\{u_\beta:\beta\in\Gamma_d\}$.
Use one unknown $z_u$ per $u\in\mathcal U$, so tokens with the same
retained prefix share an unknown. Let $\pi$ be the morphism
$\beta\mapsto z_{u_\beta}$. With additional unknowns $A_X$,
form $\mathcal S_d$ over $\Gamma_a$ from
\begin{equation}\label{eq:reduced}
               \pi(D_d(g))=A_X R_g \quad(g=(X,B,Y)),\qquad
               z_u=u \quad (u\in\mathcal U,\ |u|\le K),
\end{equation}
keeping only distinct equations. Each $z_u$ counts as one symbol.
Assigning $z_u:=u$ and $A_X:=F_X$ solves \cref{eq:reduced} with
size at most $L_d$, since only $\alpha$ can lose a nonempty suffix
in $P\alpha Q$.

\paragraph{Restoring suffixes.}
Given a solution of \cref{eq:reduced}, denote the value of $z_u$ by
$Z_u$. Keep the values of $A_X$ and let $\phi(\beta):=Z_{u_\beta}v_\beta$.
Since $P,Q$ consist of short tokens, \cref{eq:step} follows
directly from \cref{eq:reduced} when $v_\alpha=\eps$.
If $v_\alpha\ne\eps$, then $D_a(g)=R v_\alpha f(Q)$ and
$R_g=R f(Q)$ for some word $R$. In particular $|f(Q)|\le K$.
Each token $\beta$ of $Q$ is short and $|u_\beta|=|f(\beta)|\le K$,
so \cref{eq:reduced} fixes $\phi(Q)=f(Q)$. Cancelling $f(Q)$ from
both sides of $\phi(P)Z_{u_\alpha}f(Q)=A_X R f(Q)$ and appending
$v_\alpha f(Q)$ proves \cref{eq:step}, even if $Q=\eps$.
The increase in solution size is at most $K$.

\paragraph{Counting the equations.}
For a wide token $\alpha$ with $u_\alpha\ne\eps$, take an occurrence
in \cref{eq:split} attaining the longest prefix. The data
$X,P,Q,|D_a(g)|$ determine $|f(\alpha)|$ by taking lengths in
\cref{eq:split}. Hence they determine $u_\alpha$, the portion of
$F_X$ starting at $|f(P)|$ and ending at
$\min\{|F_X|,|f(P)|+|f(\alpha)|\}$. There are at most $K^2$ choices
each for $P,Q$ and at most $K$ for $|D_a(g)|$. Including the empty
word and the images of short tokens gives at most
$1+kK^5+K^2\le K^7$ unknowns $z_u$.

The left side $\pi(P)z_{u_\alpha}\pi(Q)$ has at most
$K^2\cdot K^7\cdot K^2=K^{11}$ possibilities. For fixed
$\pi(D_d(g))$ and $X$, substitute $u$ for each $z_u$ in
$\pi(D_d(g))$ and cancel the prefix $F_X$ to recover $R_g$. Thus \cref{eq:reduced} has at
most $kK^{11}+K^7$ distinct equations, each of length at most
$2K+2$ by \cref{eq:pieces}. The total length is at most $K^{16}$.
\end{proof}

\begin{proof}[Proof of \cref{lem:minimum}]
Let $m:=K^{16}$ and $T_k:=(2m+3)^{2m}$. Up to renaming unknowns
and constants separately, at most $T_k$ systems of length at most
$m$ are possible. Indeed, number the unknowns and constants from
two disjoint lists of $m$ names each. Use an equality sign, an
equation separator and a blank for padding to length $2m$.
Renaming preserves the minimum solution size, since any bijection
between the sets of constants used by two systems extends to a
permutation of $\Gamma_a$.

Let $q:=8(K+1)^2$. If $r\ge 2aq^{T_k+1}$, the $T_k+1$ integers
$aq^i$ for $1\le i\le T_k+1$ are scales. Two scales $d_1<d_2$
give systems $\mathcal S_{d_1},\mathcal S_{d_2}$ that agree up to
renaming and hence have the same minimum solution size $M$. By \cref{lem:step,lem:reduce},
\[
 \frac{d_2}{3(K+1)a}\le L_{d_2}\le M+K\le L_{d_1}+K
 \le Kd_1/a+K\le 2Kd_1/a .
\]
This contradicts $d_2/d_1\ge q>6K(K+1)$. Since $a=Hb$, we may
take $B_k:=2H q^{T_k+1}$.
\end{proof}

\paragraph{Dependence on the number of variables.}
For $k\ge2$, we have $H,K,m,q\le k^{O(k)}$, so $\log T_k\le k^{O(k)}$
and $B_k\le 2^{2^{k^{O(k)}}}$. The factor $F_k$ in \cref{sec:length}
has the same upper bound.

\clearpage
\appendix
\section{Matching lower bounds over a binary alphabet}\label{sec:lower}

We give word equations in which all $k$ variable values have length
$\Theta_k(n^k)$ simultaneously. Fix distinct letters $a,b$ and
an integer $m\ge2$. For $k=1$, the word equation
$X^m=aX^{m-1}a^{m-1}$ forces $|w_X|=m$ by length and $w_X=a^m$
by counting non-$a$ letters. The common word has length $m^2$.

Let $k\ge2$. For $1\le i\le k$ define pairs of words $(U_i,V_i)$ by
\begin{equation}\label{eq:blocks}
 (U_i,V_i):=
 \begin{cases}
   (X_1a^m,X_2) & i=1,\\
   (X_1X_i^m,X_{i+1}X_1^m) & 2\le i<k,\\
   (X_1^{m+1},X_k^m) & i=k.
 \end{cases}
\end{equation}
For $s\in\{a,b\}$ let $L_s:=U_1sU_2\cdots sU_k$ and
$R_s:=V_1sV_2\cdots sV_k$. Use the single word equation
\begin{equation}\label{eq:lower}
                             L_a L_b=R_a R_b .
\end{equation}
On each side of \cref{eq:lower} the two halves have equal expanded
lengths. Thus any solution satisfies $L_a=R_a$ and $L_b=R_b$
separately. The values of $L_a$ and $L_b$ differ exactly at their
separator positions, even if variable values contain both letters.
The same holds for $R_a$ and $R_b$. Hence the separator positions
coincide on the two sides, so $U_i=V_i$ holds for each $i$.
Conversely, any solution of all $U_i=V_i$ solves \cref{eq:lower}.

Let $x_i:=|w_{X_i}|$. Taking lengths in \cref{eq:blocks} gives
\begin{align*}
 x_2-x_1 &=m,\\
 x_{i+1}-x_1 &=m(x_i-x_1) && (2\le i<k),\\
 x_1 &=m(x_k-x_1).
\end{align*}
Thus $x_i-x_1=m^{i-1}$ for $2\le i\le k$, and $x_1=m^k$.
Counting non-$a$ letters gives the same relations with zero in place
of the initial difference $m$. Hence every value is a power of $a$.
The values $w_{X_i}=a^{x_i}$ satisfy all $k$ equalities, so the
solution is unique. The input length is $2((2k-1)m+4k-3)$ and
the common word contains $w_{X_1}^{m+1}$ of length $(m+1)m^k$.

\paragraph{The case of two variables.}
Ilie and Plandowski~\cite[Theorem~39]{ip} state that a solvable
two-variable word equation has a solution with one value of length at most
$2n$. For $k=2$, \cref{eq:lower} has length $n=6m+10$ and imposes
$X_1a^m=X_2$ and $X_1^{m+1}=X_2^m$. Its two sides start with
different variables and end with different variables, so the word equation
is reduced in the sense of~\cite[Section~2]{ip}. At $m=14$ the only
lengths are $196$ and $210$, both greater than $2n=188$.
Thus the linear bound in~\cite[Theorem~39]{ip} fails as stated.

\end{document}